\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Offline Dr. Mario is NP-complete},pdfauthor={Yan Ru Pei},pdfkeywords={computational complexity, Dr. Mario, NP-completeness, video games, falling-block puzzles, tile-matching games, offline Tetris, 3-Partition, shuffle of words, Game Boy games}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[lemma]{Remark}

\newcommand{\NP}{\mathsf{NP}}
\newcommand{\Prob}[1]{\textnormal{\textsc{#1}}}
\newcommand{\Rd}[1]{\textnormal{\textsf{#1}}}
\newcommand{\lR}{\mathsf{R}}
\newcommand{\lY}{\mathsf{Y}}
\newcommand{\lB}{\mathsf{B}}
\newcommand{\shuffle}{\mathbin{\sqcup\mkern-3.5mu\sqcup}}
\newcommand{\DM}{\mathrm{DM}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\F}[1]{\textnormal{(F#1)}}
\newcommand{\G}[1]{\textnormal{(G#1)}}

\definecolor{vR}{RGB}{205,45,45}
\definecolor{vY}{RGB}{240,195,35}
\definecolor{vB}{RGB}{55,105,205}
\definecolor{pk}{RGB}{226,226,226}
\newcommand{\Vir}[3]{\filldraw[fill=#3,draw=black,line width=0.35pt] (#1-0.5,#2-0.5) circle (0.33);}

\newcommand{\VCap}[3]{\filldraw[fill=#3,draw=black,line width=0.35pt,rounded corners=1.2pt] (#1-0.88,#2-0.88) rectangle (#1-0.12,#2+0.88); \draw[line width=0.35pt] (#1-0.88,#2) -- (#1-0.12,#2);}
\newcommand{\Pk}[2]{\fill[pk] (#1-1,#2-1) rectangle (#1,#2);}

\title{Offline Dr.~Mario is NP-complete}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 30, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24706218}{DOI 10.5281/zenodo.24706218}}}

\begin{document}
\maketitle

\begin{abstract}
Tirmazi, Tirmazi and Tran left the NP-hardness of Dr.~Mario as an open problem. We prove that offline Dr.~Mario is $\NP$-complete: given a bottle that holds only viruses and a finite sequence of capsules known in advance, it is $\NP$-complete to decide whether the player can clear all the viruses. The model keeps the rules of the 1990 NES game, as documented by its manuals and a disassembly of its code, and generalizes the size of the bottle, the capsule sequence and the virus layout, with unlimited moves between drops as in the offline Tetris of Breukelaar et al. $\NP$-hardness holds even when every capsule has two halves of one colour and no two viruses of one colour are two cells apart in a row or column; on the constructed yes-instances some play uses every capsule, removes the last virus with the last capsule and leaves the bottle empty, so the variants that require this are $\NP$-complete too. The reduction goes from 3-Partition through the shuffle problem for words over two letters: for words $u_1,\dots,u_n$ and $w$ we build, in polynomial time, a bottle and a capsule sequence that can clear it exactly when $w$ is a shuffle of $u_1,\dots,u_n$. Each word $u_i$ is a column of virus pairs, one pair per letter, and the columns are separated by walls of viruses of the third colour, which no capsule carries until every red and yellow capsule has been played. A counting lemma shows that every match removes at least as many red (yellow) capsule halves as red (yellow) viruses, with equality only when a capsule lands on a pair of its own colour; since the sequence supplies exactly one red or yellow half per red or yellow virus, every red or yellow capsule must land on the top pair of a column of its own colour. Hardness holds with or without the NES wall kick, under three readings of the top row of the bottle, for every agility between one move per drop and unlimited moves, and when only runs of exactly four cells clear; and the problem stays in $\NP$ under each of these readings, with unlimited moves or with at most $k$ moves between drops. The proof that no-instances cannot be cleared uses only rules that the 1990 manuals state or picture, that a turn or kick moves the capsule only onto cells next to its old ones, and that a capsule appears above the construction, locks only on landing, and waits for the previous resolution. Fixed width, two colours, bottles that the game's generator can produce, the game's looping capsule sequence and the survival problem remain open.
\end{abstract}

\section{Introduction}\label{sec:intro}

Dr.~Mario is a falling-block puzzle game released by Nintendo in 1990 for the Nintendo Entertainment System (NES) and for the Game Boy. The player throws vitamin capsules, each made of two coloured halves, into a bottle that holds viruses of three colours. Four cells of one colour in a vertical or horizontal line disappear, halves that lose their support fall, and the stage is cleared when no virus is left \cite[pp.~7--9]{nes90}.

Tirmazi, Tirmazi and Tran studied the complexity of generalized Game Boy games \cite{ttt24}. They write: ``We leave the NP-hardness of Dr. Mario as an open problem'' \cite[\S4, Problem~2, p.~12]{ttt24}. In the same place they note that the $\NP$-hardness of Tetris with the Super Rotation System (SRS) restricted to a single piece type was open, and state: ``We conjecture that these two problems are related.'' That Tetris question has since been settled for all tetrominoes but one: Brunner, Demaine, Hendrickson and Li proved that clearing and survival in Tetris are $\NP$-hard under SRS with any single tetromino type except the O piece, and gave polynomial-time algorithms for sequences of dominoes under a falling rotation model \cite[Abstract]{bdh26}. Our proof does not pass through Tetris, and it says nothing about the conjectured relation. Dr.~Mario never clears rows; what vanishes is decided by colours, and the capsules in our reduction are dominoes whose colours, not their shape, carry the information.

We answer the question for an offline model in the style of the offline Tetris of Breukelaar, Demaine, Hohenberger, Hoogeboom, Kosters and Liben-Nowell \cite{bdh04}: the initial bottle and the whole capsule sequence are part of the input, and the player may shift and turn the falling capsule any number of times between two drops. Everything else follows the NES game as documented by its manuals \cite{nes90,nes16} and by a disassembly of its code \cite{nos21}. Section~\ref{sec:model} gives the model, and Section~\ref{sec:general} lists exactly what is generalized. Reductions are polynomial-time many-one reductions.

\begin{theorem}\label{thm:main}
In the offline model of Section~\ref{sec:model}, the problem \Prob{DM-Clear} (given a bottle that holds only viruses and a capsule sequence, can the player clear every virus?) is $\NP$-complete. $\NP$-hardness holds even if every capsule of the sequence has two halves of the same colour and no two viruses of one colour are two cells apart in a row or column. On the constructed yes-instances some play uses every capsule, removes the last virus with the last capsule and leaves the bottle empty, so the problems \Prob{DM-Clear-Last}, \Prob{DM-Clear-All}, \Prob{DM-Empty} and \Prob{DM-$k$} of Section~\ref{sec:problems} are $\NP$-complete as well.
\end{theorem}

\begin{theorem}\label{thm:robust}
The $\NP$-hardness statements of Theorem~\ref{thm:main} hold
\begin{enumerate}[label=(\alph*),nosep]
\item under every agility rule whose plays include all plays with at most one shift or turn between consecutive drops, and are among the plays with unlimited moves between drops;
\item with or without the NES wall kick;
\item whether the row above the bottle is a wall, is free space for the falling capsule as in the NES code, or is free space in which a lock loses the game;
\item whether runs of at least four cells clear, or only runs of exactly four.
\end{enumerate}
The five problems of Theorem~\ref{thm:main} are in $\NP$ with unlimited moves between drops and with at most $k$ moves between drops ($k\ge1$), under each combination of the readings in (b), (c) and (d).
\end{theorem}

Both theorems rest on an embedding of the shuffle problem for words. A word $w$ is a \emph{shuffle} of words $u_1,\dots,u_n$ if the positions of $w$ can be split into $n$ subsequences that spell $u_1,\dots,u_n$.

\begin{theorem}\label{thm:shuffle}
Let $u_1,\dots,u_n$ ($n\ge2$) and $w$ be words over $\{\lR,\lY\}$ such that $w$ has as many letters $\lR$ as $u_1,\dots,u_n$ together, and as many letters $\lY$. The instance $I(u_1,\dots,u_n;w)$ of Section~\ref{sec:construction}, which can be computed in time polynomial in $n+|w|$, is a yes-instance of \Prob{DM-Clear} if and only if $w$ is a shuffle of $u_1,\dots,u_n$.
\end{theorem}

\paragraph{The reduction.} Each word $u_i$ becomes a \emph{shaft}, a column of virus \emph{pairs}, two vertically adjacent viruses of one colour for each letter, read from the top down. A capsule of two halves of colour $c$ dropped onto a pair of colour $c$ makes a vertical line of exactly four cells, which disappears and leaves nothing behind. The capsule sequence spells $w$, one single-coloured capsule per letter, followed by blue capsules. Between the shafts stand walls of blue viruses, arranged in runs of two with dead-end pockets between them; no blue half exists until every red and yellow capsule has been played, so while the order of $w$ matters the walls cannot be broken, and the region of a shaft below its highest virus is sealed off from the top of the bottle. A counting lemma (Lemma~\ref{lem:count}) shows that every round of matches removes at least as many red (yellow) capsule halves as red (yellow) viruses, with equality only for ``a pair plus a capsule of its colour''; since the sequence supplies exactly two red or yellow halves for each red or yellow pair, every red or yellow capsule must land on the top pair of some shaft of its own colour. So a clearing play deals the letters of $w$ to the words $u_i$ in order, which is a shuffle. Once the red and yellow viruses are gone, the blue capsules clear the walls pair by pair. Theorem~\ref{thm:main} follows by the standard reduction from 3-Partition to the shuffle problem (Lemma~\ref{lem:S}).

\paragraph{Credits.} The offline model with a given piece sequence and unlimited moves between drops, the use of 3-Partition, and the layout of ``buckets'' that pieces must fill are Breukelaar et al.'s \cite{bdh04}; we take the statement of 3-Partition from Asif et al.\ \cite[Def.~4.2]{acd20}, and its strong $\NP$-completeness is due to Garey and Johnson \cite{gj79} (as stated in \cite[Thm.~1]{bdh04}). $\NP$-completeness of the shuffle problem for an unbounded number of words goes back to Mansfield \cite{man83} and to Warmuth and Haussler \cite{wh84}; Buss and Soltys reduce 3-Partition to the related problem of recognizing a shuffle of a word with itself \cite{bs14}. We use none of these proofs: Lemma~\ref{lem:S} below is self-contained. New here are the reduction from the shuffle problem to Dr.~Mario, its pair, shaft and wall gadgets, and the counting lemma, which makes the supply of capsule halves exactly tight without any assumption on where the halves are placed.

\paragraph{Scope.} The result is for the NES game. The Game Boy version, which Tirmazi et al.\ name, is documented only by its booklet; Section~\ref{sec:robust} lists what a transfer needs. Both the width and the height of the bottle grow with the instance. We do not treat a bottle of fixed width such as the real width $8$, two colours, bottles that the game's virus generator can produce, the game's own capsule sequence, real-time agility, or the survival problem (Section~\ref{sec:open}).

\paragraph{Organization.} Section~\ref{sec:model} gives the game, the model, the decision problems and the rule facts the proof uses. Section~\ref{sec:shuffle} reduces 3-Partition to the shuffle problem. Section~\ref{sec:construction} builds the instance, Section~\ref{sec:if} clears it when $w$ is a shuffle, and Section~\ref{sec:onlyif} proves the converse. Section~\ref{sec:proofs} proves Theorems~\ref{thm:main} and~\ref{thm:shuffle} and membership in $\NP$, Section~\ref{sec:robust} proves Theorem~\ref{thm:robust}, and Section~\ref{sec:open} lists open questions. Appendix~\ref{app:checks} reports computer checks; the proofs do not depend on them.

\section{The game and the model}\label{sec:model}

\subsection{Dr.~Mario}\label{sec:game}

The NES booklet \cite{nes90} describes the game as follows. The control pad moves the falling capsule left and right, and pressing down makes it drop quickly; the A and B buttons rotate it clockwise and counterclockwise \cite[p.~4]{nes90}. Four cells of one colour in a vertical or horizontal line disappear, viruses included: ``Four of the same color are in a vertical row. These four disappear, taking the virus with them'' \cite[p.~7, Example~1]{nes90}. Halves left without support fall, and the falls can complete further lines \cite[p.~7]{nes90}. Capsules come in all colour combinations of red, yellow and blue, and viruses in these three colours \cite[p.~8]{nes90}. ``When all of the viruses in a bottle are destroyed, you progress to the next stage. If the bottle gets filled all the way to the top, the game is over'' \cite[p.~9]{nes90}. The Game Boy booklet gives the same controls, the same rotation figure, the same rule for four in a line and the same falling halves, with black, gray and white for the colours \cite[pp.~4--5, 8--10]{gb90}; the booklet of the 2016 NES Classic Edition says that ``four or more'' cells of one colour in a line clear \cite[p.~4]{nes16}.

The booklets do not say how large the bottle is, where a capsule appears, about which cell it turns, what happens next to a wall, when a capsule locks, or whether matches wait for falls. For these we use a third-party disassembly of the NES cartridge (revision A) \cite{nos21}. The bottle is $8$ cells wide and $16$ high. A capsule appears lying horizontally in columns $4$ and $5$ of the top row, and if one of these cells is occupied the game is lost. The capsule moves down one row on each gravity step or soft-drop step, and when it cannot move down it locks at once. A turn to a vertical position needs the cell above the left half; a turn to a horizontal position needs the cell to the right of the lower half, and if that cell is blocked the capsule moves one column to the left instead (the wall kick). After a lock, unsupported halves fall until nothing can fall; then every line of four or more cells of one colour is removed, all at once, and the two steps repeat. A horizontal capsule with one supported half stays in place. The stage ends as soon as the virus count reaches $0$. We know of no source that says whether the original 1990 cartridge differs from revision A in any of these points.

\subsection{The offline model}\label{sec:offline}

Our model $\DM(W,H)$ fixes the following rules.

\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Bottle.} Columns $1,\dots,W$ from left to right and rows $1,\dots,H$ from bottom to top, $W\ge2$. Cells outside the bottle are walls, like the ``always-occupied sentinels'' of Breukelaar et al.\ \cite[\S2]{bdh04} (but see the top-row readings below).
\item \emph{Contents.} A cell is empty, holds a \emph{virus} of a colour $c\in\{\lR,\lY,\lB\}$ (red, yellow, blue), or holds a \emph{half} of colour $c$; a half is single or joined to one orthogonally adjacent half, and a joined pair is a horizontal or vertical \emph{capsule}. Viruses never move.
\item \emph{Sequence.} A list of $p$ capsules $(c_1,c'_1),\dots,(c_p,c'_p)$ of ordered colour pairs, part of the input.
\item \emph{Spawn and loss.} Capsule $i$ appears after the resolution of capsule $i-1$ has ended, horizontally, $c_i$ on the left, in the cells $(s,H)$ and $(s+1,H)$ with $s=\lceil W/2\rceil$ (for $W=8$ these are the NES columns $4,5$). If one of these cells is occupied, the game is lost. Nothing else loses.
\item \emph{Falling capsule.} Its position is $(x,y,o)$ with pivot $(x,y)$ and orientation $o\in\{0,1,2,3\}$; it occupies $(x,y),(x+1,y)$ if $o$ is even and $(x,y),(x,y+1)$ if $o$ is odd. The falling capsule is not part of the bottle, and ``empty'' below refers to the bottle. The moves are: a \emph{shift} left or right by one column, allowed if both new cells are inside the bottle and empty; a \emph{turn} clockwise ($o\mapsto o-1 \bmod 4$) or counterclockwise ($o\mapsto o+1\bmod 4$), where turning to vertical needs the cell $(x,y+1)$ to be inside and empty and otherwise fails, and turning to horizontal needs the cell $(x+1,y)$ to be inside and empty and otherwise moves the pivot to $(x-1,y)$ if that cell is inside and empty (the wall kick), and fails if not; a \emph{drop} by one row, allowed if both new cells are inside and empty. If a drop is not allowed, the capsule \emph{locks} where it is. There is no hard drop and no upward move.
\item \emph{Agility.} Any finite number of shifts and turns between two consecutive drops, as in offline Tetris, where Breukelaar et al.\ ``begin by allowing the player an arbitrary number of shifts and rotations before the current piece drops in height'' \cite[\S1]{bdh04}.
\item \emph{Resolution.} After a lock both halves are written into the bottle, joined. Then repeat: (1) \emph{settle}: while some piece is unsupported, it falls by one row; a single half or a vertical capsule falls if the cell below its lowest cell is empty, a horizontal capsule only if both cells below it are empty, and viruses never fall; (2) \emph{match}: mark every cell of every maximal horizontal or vertical run of at least four non-empty cells of one colour, viruses and halves alike; (3) if nothing is marked the resolution ends; otherwise remove the marked cells (a half whose partner is removed becomes single), and if no virus is left the stage is cleared at once; otherwise go to (1). Every round removes at least four cells, so a resolution ends. The player does not act during a resolution.
\end{itemize}

\noindent We name the readings that vary in Theorem~\ref{thm:robust}; the first of each list is the one fixed above.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Rotation}: \Rd{ROT-NES} (with the wall kick) or \Rd{ROT-NOKICK} (without).
\item \emph{Top row}: \Rd{TOP-WALL}: the cells above row $H$ are walls, so a capsule in row $H$ cannot turn vertical. \Rd{TOP-NES}, as in the NES code: the cells of row $H+1$ count as empty for the falling capsule, and if a capsule locks with a half in row $H+1$, that half vanishes. \Rd{TOP-LOSS}: as \Rd{TOP-NES}, but a lock with a half above row $H$ loses the game.
\item \emph{Agility}: \Rd{AG-$\infty$} (unlimited) or \Rd{AG-$k$}, at most $k$ shifts and turns between consecutive drops. Real-time play, with the frame timings of the cartridge, is not modelled.
\item \emph{Match}: \Rd{MATCH-4} (maximal runs of at least four clear) or \Rd{MATCH-EXACT}, the literal reading of the 1990 booklets, in which a maximal run clears only if it has exactly four cells.
\end{itemize}

\subsection{What is generalized}\label{sec:general}

Tirmazi et al.\ state their convention for all the games they study: ``We only generalize the map size and leave all other game mechanics unchanged'' \cite[\S1.1, p.~2]{ttt24}. They give no model of Dr.~Mario. Our model generalizes the bottle size as they do, and it makes the following further generalizations, which follow offline Tetris \cite{bdh04}.
\begin{itemize}[nosep]
\item The capsule sequence is an arbitrary list given in the input. The cartridge draws a sequence of $128$ capsules before a game and repeats it with period $128$ \cite[Capsule Generation]{tw}, \cite[constant \texttt{pillsReserveSize}]{nos21}.
\item The initial bottle is an arbitrary well-formed bottle of viruses (Section~\ref{sec:problems}). The cartridge places viruses with a random generator, below a maximum row and under a local colour rule \cite[Virus Generation]{tw}; our bottles obey that colour rule (Theorem~\ref{thm:main}) but are not claimed to be outputs of the generator.
\item The player has unlimited moves between drops; real-time limits are dropped, together with the score, the preview of the next capsule, the speed levels and the two-player mode.
\item The spawn columns $\lceil W/2\rceil$, $\lceil W/2\rceil+1$ for $W\ne8$ and the reading \Rd{TOP-WALL} are modelling conventions; Theorem~\ref{thm:robust} and Section~\ref{sec:robust} show that the result does not depend on them.
\end{itemize}
A result for this model answers Problem~2 of \cite{ttt24} for the offline game, not for the game with its own capsule and virus generators.

\subsection{Decision problems}\label{sec:problems}

The input is $W$, $H$, the bottle (all $WH$ cells) and the sequence; its size is $WH+p$. A bottle is \emph{well-formed} if its links are consistent, no piece is unsupported, it has no run of four or more cells of one colour, and both spawn cells are empty. Our inputs are well-formed bottles that hold only viruses, as at the start of every stage of the real game; hardness for them implies hardness when the initial bottle may also hold capsule debris. A \emph{play of capsules $1,\dots,t$} places each of them at a lock position that is reachable after the resolution of the previous one, with no loss at any of the $t$ spawns and with some virus left before the resolution of capsule $t$.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \Prob{DM-Clear}: is there $t\le p$ and a play of capsules $1,\dots,t$ after which no virus remains? The stage ends with the last virus, as in the game, and the remaining capsules are not used.
\item \Prob{DM-Clear-Last}: the same with $t=p$.
\item \Prob{DM-Clear-All}: with the stop rule switched off (resolutions run to the end, and capsules keep coming after the last virus), is there a play of all $p$ capsules without a loss that leaves no virus?
\item \Prob{DM-Empty}: with the stop rule switched off, is there a play of capsules $1,\dots,t$ for some $t$ after which the bottle is empty?
\item \Prob{DM-$k$}: is there a play that removes at least $k$ viruses? Here $k$ is part of the input.
\end{itemize}
A yes-instance of \Prob{DM-Clear-Last}, \Prob{DM-Clear-All} or \Prob{DM-Empty} is a yes-instance of \Prob{DM-Clear} (stop the play at the first moment no virus is left), and \Prob{DM-Clear} is \Prob{DM-$k$} with $k$ the number of viruses. The survival problem (play all $p$ capsules without a loss) is not treated here.

\subsection{The rule facts the proof uses}\label{sec:facts}

The proof that a clearing play yields a shuffle (Section~\ref{sec:onlyif}) uses the following facts and nothing else about the rules. Here $T$ denotes the height of the construction (Section~\ref{sec:construction}).
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item[\F1] Viruses never move. A locked half moves only by one-row falls, so it stays in its column.
\item[\F2] Every move of the falling capsule puts it on empty cells, each of which is one of its previous cells or orthogonally adjacent to one. (Shifts and drops translate by one cell; a turn keeps the pivot cell, or with the kick keeps the old pivot as its right cell.)
\item[\F3] A capsule locks only where a drop is blocked; in particular a vertical capsule locks only with the floor or a non-empty cell directly below its lower half.
\item[\F4] Cells disappear only in the rounds of a resolution, and a round removes exactly the cells of all maximal horizontal or vertical runs of at least four non-empty cells of one colour.
\item[\F5] A half of colour $c$ enters the bottle only when a capsule with a half of colour $c$ locks.
\item[\F6] Every capsule appears in cells above row $T$.
\item[\F7] One capsule at a time: the bottle does not change while a capsule falls, and capsule $i+1$ appears only after the resolution of capsule $i$ has ended.
\end{itemize}
By \F2 and \F7, all cells that a capsule ever occupies, in particular the cells where it locks, lie in the $4$-connected component of the empty cells of the bottle that contains the spawn cells.

\F1, \F2 up to the kick, \F4 for runs of exactly four, and \F5 are stated or pictured in the 1990 booklets \cite{nes90,gb90}. \F3, \F6 and \F7 are not, and for the NES we take them from the disassembly; they hold in every version of the game in which a capsule appears at the top, locks only on landing, and waits for the resolution of the previous capsule. A delay before locking does not affect \F3, since a slide after landing is a move and \F2 covers it. The proof does not use the order of settling and matching, the one-sided support of horizontal capsules, the wall kick, the behaviour of the top row, or the moment at which the stage ends.

The opposite direction (Section~\ref{sec:if}) uses a single kind of play: a capsule appears with the top two rows of the bottle empty, drops one row, turns vertical with every cell around it empty, shifts and drops through empty rows, falls down an empty column, and locks when it cannot drop further; a vertical line of exactly four cells of one colour, two viruses under two halves, disappears. No other match ever forms, nothing falls after a match, and the last virus disappears with the last capsule.

\section{Shuffles and 3-Partition}\label{sec:shuffle}

\Prob{3-Partition} asks, for nonnegative integers $a_1,\dots,a_{3m}$ and $K$ with $\sum_i a_i=mK$ and $K/4<a_i<K/2$ for all $i$, whether the indices can be partitioned into $m$ sets of size three whose numbers each sum to $K$ \cite[Def.~4.2]{acd20}. It is $\NP$-complete in the strong sense \cite{gj79}, \cite[Thm.~1]{bdh04}, so it remains $\NP$-hard when the numbers are written in unary.

A word $w$ is a \emph{shuffle} of words $u_1,\dots,u_n$, written $w\in u_1\shuffle\cdots\shuffle u_n$, if the positions of $w$ can be split into $n$ subsequences that spell $u_1,\dots,u_n$. Equivalently, reading $w$ from left to right, each letter can be given to a word $u_i$ of which it is the next unread letter, so that at the end every $u_i$ has been read completely. Then the letter counts of $w$ and of $u_1,\dots,u_n$ together agree. For a fixed number of words, a dynamic programme over the tuples of prefix lengths decides the shuffle problem in polynomial time. With an unbounded number of words it is $\NP$-complete \cite{man83,wh84}. The following form, over two letters, is all we need; its proof is short and self-contained.

\begin{lemma}\label{lem:S}
Let $(a_1,\dots,a_{3m};K)$ be an instance of \Prob{3-Partition}. Put $u_i=\lR^{a_i}\lY^{a_i}$ for $i=1,\dots,3m$, and $w=(\lR^K\lY^K)^m$. Then $w\in u_1\shuffle\cdots\shuffle u_{3m}$ if and only if the instance has a solution.
\end{lemma}

\begin{proof}
($\Leftarrow$) Let $A_1,\dots,A_m$ be the triples of a solution. In the $j$-th block $\lR^K\lY^K$ of $w$, give the $K$ letters $\lR$ to the three words of $A_j$, $a_i$ to each, and then the $K$ letters $\lY$ to the same words.

($\Rightarrow$) Fix an assignment of the letters of $w$ to the words. We show by induction on $j$ that before block $j$ every word is either unread or completely read. Let $S_j$ be the set of words that read at least one $\lY$ of block $j$. A word reads a $\lY$ only after all its letters $\lR$, and a word of $S_j$ was unread before block $j$, so it read all its $a_i$ letters $\lR$ among the $K$ letters $\lR$ of block $j$; hence $\sum_{i\in S_j}a_i\le K$. The $K$ letters $\lY$ of block $j$ are all read by words of $S_j$, at most $a_i$ by word $i$; hence $K\le\sum_{i\in S_j}a_i$. So $\sum_{i\in S_j}a_i=K$, every word of $S_j$ is completely read within block $j$, and all $K$ letters $\lR$ of block $j$ went to words of $S_j$, so no other word was touched. This completes the induction. At the end every word is read. Since $K/4<a_i$ forces $K>0$ and $a_i\ge1$, every word has a letter $\lY$ and lies in exactly one set $S_j$. So $S_1,\dots,S_m$ partition the indices into sets of sum $K$, and by $K/4<a_i<K/2$ each has exactly three elements.
\end{proof}

\section{The construction}\label{sec:construction}

Let $u_1,\dots,u_n$ ($n\ge2$) be words over $\{\lR,\lY\}$ of lengths $\ell_1,\dots,\ell_n$ with $L=\max_i\ell_i\ge1$, and let $w$ be a word over $\{\lR,\lY\}$ whose letter counts agree with those of $u_1,\dots,u_n$ together. The instance $I(u_1,\dots,u_n;w)$ consists of a bottle and a capsule sequence, as follows (Figure~\ref{fig:instance}). Coordinates are those of Section~\ref{sec:offline}.

\begin{itemize}[leftmargin=*,itemsep=1pt]
\item \emph{Sizes.} $W=4n-3$; $T=4\lceil 7L/4\rceil$, the height of the walls, so that $T\equiv0\pmod 4$ and $T\ge7L$; and $H=T+\lceil W/2\rceil+6=T+2n+5$. The rows $T+1,\dots,H$ form the \emph{headroom} and are empty.
\item \emph{Shafts.} Shaft $i$ ($i=1,\dots,n$) is the column $x_i=4i-3$; so the first shaft touches the left side of the bottle and the last one the right side. For $q=0,\dots,\ell_i-1$, the cells $(x_i,7q+1)$ and $(x_i,7q+2)$ hold two viruses of the colour of the $(\ell_i-q)$-th letter of $u_i$; these two viruses form a \emph{pair}. Read from the top down, the pairs of shaft $i$ spell $u_i$; consecutive pairs are separated by five empty cells, and the lowest pair stands on the floor. Shaft columns hold nothing else.
\item \emph{Walls.} Wall block $i$ ($i=1,\dots,n-1$) consists of the three columns $x_i+1,x_i+2,x_i+3$ between shafts $i$ and $i+1$, rows $1,\dots,T$. Column $x_i+1$ holds a blue virus in every row $y\equiv1,2\pmod 4$, and columns $x_i+2$, $x_i+3$ hold a blue virus in every row $y\equiv3,0\pmod 4$. The other cells of the block are empty and form \emph{pockets}: for $k=0,\dots,T/4-1$, the \emph{right pocket} $\{(x_i+1,4k+3),(x_i+1,4k+4)\}$ of shaft $i$ and the \emph{left pocket} $\{x_i+2,x_i+3\}\times\{4k+1,4k+2\}$ of shaft $i+1$. Two vertically adjacent blue viruses of one wall column form a \emph{blue pair}.
\item \emph{Sequence.} Phase~1: for each letter $c$ of $w$, in order, the capsule $(c,c)$. Phase~2: $N_\lB=3T(n-1)/4$ capsules $(\lB,\lB)$, one for each blue pair. In all, $p=|w|+N_\lB$ capsules.
\end{itemize}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.36cm,y=0.36cm]
\foreach \k in {0,...,3}{
  \Pk{2}{4*\k+3}\Pk{2}{4*\k+4}
  \Pk{3}{4*\k+1}\Pk{3}{4*\k+2}\Pk{4}{4*\k+1}\Pk{4}{4*\k+2}}
\draw[gray!55,line width=0.2pt,step=1] (0,0) grid (5,25);
\foreach \k in {0,...,3}{
  \Vir{2}{4*\k+1}{vB}\Vir{2}{4*\k+2}{vB}
  \Vir{3}{4*\k+3}{vB}\Vir{3}{4*\k+4}{vB}\Vir{4}{4*\k+3}{vB}\Vir{4}{4*\k+4}{vB}}
\Vir{1}{1}{vY}\Vir{1}{2}{vY}\Vir{1}{8}{vR}\Vir{1}{9}{vR}
\Vir{5}{1}{vR}\Vir{5}{2}{vR}\Vir{5}{8}{vY}\Vir{5}{9}{vY}
\draw[line width=0.7pt,dashed] (2,24) rectangle (4,25);
\draw[line width=0.5pt,densely dotted] (-0.3,16) -- (5.3,16);
\draw[line width=0.9pt] (0,25.6) -- (0,0) -- (5,0) -- (5,25.6);
\foreach \r in {1,5,9,13,16,20,25} \node[left,font=\scriptsize] at (0,\r-0.5) {$\r$};
\foreach \c in {1,...,5} \node[below,font=\scriptsize] at (\c-0.5,0) {$\c$};
\node[right,font=\scriptsize,align=left] at (5.4,20.5) {headroom\\(rows $17$--$25$)};
\node[right,font=\scriptsize] at (5.4,24.5) {spawn cells};
\node[right,font=\scriptsize,align=left] at (5.4,8.5) {shaft $2$ spells\\$u_2=\lY\lR$};
\node[left,font=\scriptsize,align=right] at (-1.6,8.5) {shaft $1$ spells\\$u_1=\lR\lY$};
\end{tikzpicture}
\hspace{1.6cm}
\begin{tikzpicture}[x=0.62cm,y=0.62cm]
\Pk{2}{3}\Pk{2}{4}\Pk{3}{1}\Pk{3}{2}\Pk{4}{1}\Pk{4}{2}
\draw[gray!55,line width=0.2pt,step=1] (0,0) grid (5,4);
\Vir{2}{1}{vB}\Vir{2}{2}{vB}\Vir{3}{3}{vB}\Vir{3}{4}{vB}\Vir{4}{3}{vB}\Vir{4}{4}{vB}
\foreach \r in {1,...,4} \node[font=\scriptsize,gray] at (0.5,\r-0.5) {$s$};
\foreach \r in {1,...,4} \node[font=\scriptsize,gray] at (4.5,\r-0.5) {$s'$};
\node[left,font=\scriptsize] at (0,0.5) {$4k+1$};
\node[left,font=\scriptsize] at (0,1.5) {$4k+2$};
\node[left,font=\scriptsize] at (0,2.5) {$4k+3$};
\node[left,font=\scriptsize] at (0,3.5) {$4k+4$};
\node[below,font=\scriptsize] at (0.5,0) {$x_i$};
\node[below,font=\scriptsize] at (2.5,0) {$x_i+2$};
\node[below,font=\scriptsize] at (4.5,0) {$x_{i+1}$};
\node[font=\footnotesize\sffamily] at (1.5,3.0) {R};
\node[font=\footnotesize\sffamily] at (3.0,1.0) {L};
\end{tikzpicture}
\caption{Left: the instance $I(\lR\lY,\lY\lR;\lR\lY\lY\lR)$ ($n=2$, $W=5$, $T=16$, $H=25$); circles are blue, red and yellow viruses, shaded cells are pockets, and the dotted line is the top of the walls. Its sequence is $(\lR,\lR),(\lY,\lY),(\lY,\lY),(\lR,\lR)$ followed by $12$ capsules $(\lB,\lB)$. Right: one period of four rows of wall block $i$, with the right pocket of shaft $i$ (R) and the left pocket of shaft $i+1$ (L); $s$ and $s'$ are cells of shafts $i$ and $i+1$.}\label{fig:instance}
\end{figure}

\begin{lemma}\label{lem:wf}
The bottle of $I(u_1,\dots,u_n;w)$ is well-formed and holds only viruses, and no two viruses of one colour are two cells apart in a row or column. Its size is polynomial in $n+|w|$: $W=4n-3$, $H\le7L+2n+8$ and $p\le|w|+3(7L+3)(n-1)/4$, with $L\le|w|$.
\end{lemma}

\begin{proof}
Only viruses, so links and support are trivial. In a shaft column the viruses form vertical runs of two, and in a wall column vertical runs of two (rows $4k+1,4k+2$ or $4k+3,4k+4$). Horizontally, columns $x_i+2,x_i+3$ give runs of two, and shaft columns hold no blue virus while wall columns hold no red or yellow one; so no run has three cells or more. The spawn cells lie in row $H>T$ and are empty.

Two cells apart in a column: rows $y$ and $y+2$ of a wall column are never both blue, and in a shaft column the virus rows $7q+1,7q+2,7q+8,7q+9$ are never two apart. Two cells apart in a row: columns $x_i+1$ and $x_i+3$ are blue in disjoint classes of rows modulo $4$, and so are columns $x_i+3$ and $x_i+5=x_{i+1}+1$; a shaft column and a column two to its left or right hold different colours (red or yellow against blue); and shaft columns are four apart. The size bounds follow from $T\le7L+3$, and $L\le\sum_i\ell_i=|w|$.
\end{proof}

We record the geometric facts used below; they follow from the definitions and the right part of Figure~\ref{fig:instance}.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item[\G1] Red and yellow viruses lie only in shaft columns, and between two shaft columns there are at least three other columns.
\item[\G2] In a shaft column the viruses form the pairs, and between two different pairs of one column there are at least five cells.
\item[\G3] Blue viruses lie only in wall columns, in blue pairs, and the cell below each blue pair is empty or is the floor.
\item[\G4] Every orthogonal neighbour of a pocket cell is a cell of the same pocket, a cell holding a blue virus in the initial bottle, the floor, a cell of the pocket's own shaft column in one of the pocket's two rows, or, only for the topmost right pockets (rows $T-1,T$), the headroom cell above. Indeed a right pocket $(x_i+1;\,4k+3,4k+4)$ has blue to its right (column $x_i+2$, same rows), blue below (row $4k+2$) and blue or headroom above (row $4k+5$); a left pocket $\{x_i+2,x_i+3\}\times\{4k+1,4k+2\}$ has blue to its left (column $x_i+1$), blue or the floor below (row $4k$), blue above (row $4k+3\le T$), and shaft $i+1$ to its right.
\end{itemize}

\section{Clearing the bottle when \texorpdfstring{$w$}{w} is a shuffle}\label{sec:if}

\begin{lemma}\label{lem:if}
If $w\in u_1\shuffle\cdots\shuffle u_n$, then the bottle of $I(u_1,\dots,u_n;w)$ can be cleared by a play that uses all $p$ capsules, removes the last virus in the resolution of capsule $p$ and leaves the bottle empty. In this play there is at most one shift or turn between two consecutive drops, the only turns are turns from horizontal to vertical with the cell above the pivot empty, no locked half is ever above row $T+2$, and rows $H-1$ and $H$ are empty at every spawn.
\end{lemma}

\begin{proof}
Fix an assignment $\sigma$ of the letters of $w$ to the words, as in the definition of a shuffle: letter $t$ is given to word $u_{\sigma(t)}$.

\emph{Steering.} Every capsule is steered the same way to a target column $x$: one drop, one turn to vertical, then alternately one drop and one shift towards $x$, and then drops until it locks. The spawn column is $s=\lceil W/2\rceil=2n-1$ and $|x-s|\le 2n-2=\lfloor W/2\rfloor$, so the turn happens with the pivot in row $H-1$ and every shift with the pivot in a row at least $H-1-\lfloor W/2\rfloor=T+6$. Below we show that no cell above row $T+2$ is ever occupied, so all these moves are legal; the turn needs the cell $(s,H)$, which is empty.

\emph{Phase 1.} Capsule $t$, of colour $c=w_t$, is steered into shaft $\sigma(t)$. Invariant before each capsule: the bottle holds no half, and each shaft has lost its top pairs, as many as letters were given to it so far, and nothing else. The shaft column is empty above its top remaining pair, at rows $Y-1,Y$ say, so the capsule falls to rows $Y+1,Y+2$ and locks there (Figure~\ref{fig:gadgets}, left); these rows are at most $7L-3\le T-3$. By the choice of $\sigma$, the pair has colour $c$. The cell below the pair is empty or the floor, and the cell above the capsule is empty, so the column holds a vertical run of exactly four cells of colour $c$, which the round removes. There is no other run: the bottle had none, the only new cells are the capsule's, and their horizontal neighbours are wall cells (blue or empty) or the side of the bottle. Nothing is left to fall, and the invariant holds again. After $|w|$ capsules every shaft has been read completely, so all red and yellow viruses are gone and the bottle holds exactly the initial blue viruses.

\emph{Phase 2.} Invariant: the bottle holds only complete blue pairs and no half. Take the highest row $y$ that holds a virus and a virus $v=(x,y)$ in it. It is the upper virus of a blue pair at rows $y-1,y$, and every row above $y$ is empty. Steer a capsule $(\lB,\lB)$ into column $x$; it locks at rows $y+1,y+2\le T+2$. The cell $(x,y-2)$ holds no virus by \G3 and no half, so the vertical run in column $x$ is exactly the blue pair and the capsule. Rows $y+1,y+2$ hold nothing else, and the remaining viruses form no run, since they are a subset of the initial ones. So the round removes exactly these four cells (Figure~\ref{fig:gadgets}, right), and the invariant holds again. Each capsule removes one blue pair, so capsule $|w|+N_\lB=p$ removes the last one and leaves the bottle empty.
\end{proof}

\begin{figure}[b]
\centering
\begin{tikzpicture}[x=0.42cm,y=0.42cm]
\begin{scope}
\draw[gray!55,line width=0.2pt,step=1] (0,0) grid (1,7);
\Vir{1}{2}{vR}\Vir{1}{3}{vR}
\VCap{1}{6}{vR}
\draw[->,line width=0.4pt] (1.45,6.5) -- (1.45,4.6);
\node[left,font=\scriptsize] at (0,2.5) {$Y$};
\node[left,font=\scriptsize] at (0,1.5) {$Y{-}1$};
\end{scope}
\begin{scope}[shift={(3,0)}]
\draw[gray!55,line width=0.2pt,step=1] (0,0) grid (1,7);
\Vir{1}{2}{vR}\Vir{1}{3}{vR}
\VCap{1}{4}{vR}
\end{scope}
\begin{scope}[shift={(6,0)}]
\draw[gray!55,line width=0.2pt,step=1] (0,0) grid (1,7);
\end{scope}
\draw[->,line width=0.4pt] (1.8,3.5) -- (2.8,3.5);
\draw[->,line width=0.4pt] (4.5,3.5) -- (5.5,3.5);
\node[font=\scriptsize] at (3.5,-1) {phase 1};
\begin{scope}[shift={(11,0)}]
\draw[gray!55,line width=0.2pt,step=1] (0,0) grid (2,7);
\Vir{1}{1}{vB}\Vir{2}{2}{vB}\Vir{2}{3}{vB}
\VCap{2}{6}{vB}
\draw[->,line width=0.4pt] (2.45,6.5) -- (2.45,4.6);
\end{scope}
\begin{scope}[shift={(15,0)}]
\draw[gray!55,line width=0.2pt,step=1] (0,0) grid (2,7);
\Vir{1}{1}{vB}\Vir{2}{2}{vB}\Vir{2}{3}{vB}
\VCap{2}{4}{vB}
\end{scope}
\begin{scope}[shift={(19,0)}]
\draw[gray!55,line width=0.2pt,step=1] (0,0) grid (2,7);
\Vir{1}{1}{vB}
\end{scope}
\draw[->,line width=0.4pt] (13.8,3.5) -- (14.8,3.5);
\draw[->,line width=0.4pt] (17.5,3.5) -- (18.5,3.5);
\node[font=\scriptsize] at (16,-1) {phase 2};
\end{tikzpicture}
\caption{The two kinds of match in the play of Lemma~\ref{lem:if}. Left: a capsule $(\lR,\lR)$ falls down a shaft onto its top pair, at rows $Y-1,Y$, and the column of exactly four red cells disappears. Right: a capsule $(\lB,\lB)$ lands on the highest blue pair; everything above that pair is empty.}\label{fig:gadgets}
\end{figure}

\section{Clearing the bottle forces a shuffle}\label{sec:onlyif}

Fix a play that clears the bottle of $I(u_1,\dots,u_n;w)$, under the rules of Section~\ref{sec:offline}. We call \emph{phase~1} the time up to the lock of capsule $|w|$; by \F5, no blue half enters the bottle in phase~1. For a colour $c$ and a round of a resolution, $V_c$ and $H_c$ denote the numbers of viruses and of halves of colour $c$ that the round removes.

The plan is as follows. In phase~1 the walls stand (Lemma~\ref{lem:walls}), so the part of a shaft below its highest virus cannot be reached (Lemma~\ref{lem:sealed}). Without any assumption on the walls, every round removes at least as many red (yellow) halves as red (yellow) viruses, with equality only for a pair and two halves of its colour above or below it (Lemma~\ref{lem:count}). As the sequence supplies exactly two red or yellow halves per red or yellow pair, every round must be of that kind (Lemma~\ref{lem:noslack}), which forces each red or yellow capsule onto the top pair of a shaft of its own colour (Lemma~\ref{lem:stack}). Placements outside the shafts, horizontal or crossing runs, chains, and halves stored in the walls until the walls break are all excluded by the count, whatever their shape.

\begin{lemma}\label{lem:walls}
Until the first capsule $(\lB,\lB)$ locks, the blue cells of the bottle are exactly the blue viruses of the initial bottle.
\end{lemma}

\begin{proof}
No blue half exists \F5, viruses do not move \F1, and the initial blue viruses contain no run of four (Lemma~\ref{lem:wf}); neither does any subset of them. By \F4 none of them is removed.
\end{proof}

\begin{lemma}\label{lem:sealed}
Suppose that no blue half has entered the bottle. Let $x_i$ be a shaft column that still holds a red or yellow virus, and let $Y$ be the row of its highest one. Then no capsule that locks now occupies a cell $(x_i,y)$ with $y<Y$.
\end{lemma}

\begin{proof}
We have $Y\le 7L-5\le T-5$. Let $Z$ be the set of empty cells that lie either in column $x_i$ below row $Y$, or in a pocket of shaft $i$ that has a cell in a row below $Y$. Such a pocket has rows $r,r+1$ with $r<Y$, so its rows are at most $Y\le T-5$, and it is not a topmost pocket. We show that every empty orthogonal neighbour of a cell of $Z$ lies in $Z$. For a cell $(x_i,y)$ with $y<Y$: its vertical neighbours lie in column $x_i$ at rows at most $Y$, so they lie in $Z$ if they are empty, except $(x_i,Y)$, which holds the virus; its horizontal neighbours are the side of the bottle, a blue virus (still present by Lemma~\ref{lem:walls}), or a cell of a pocket of shaft $i$ that meets row $y<Y$. For a cell of a pocket, \G4 and Lemma~\ref{lem:walls} leave only cells of the same pocket and cells $(x_i,y')$ with $y'$ a row of the pocket, so $y'\le Y$; such a cell holds the virus if $y'=Y$, and lies in $Z$ if $y'<Y$ and it is empty. So $Z$ is a union of $4$-connected components of the empty cells, and it has no cell above row $Y$, so it does not contain the spawn cells, which lie above row $T$ \F6. The bottle does not change while the capsule falls \F7, so by \F2 the capsule never occupies a cell of $Z$; and it cannot occupy a non-empty cell.
\end{proof}

\begin{lemma}[counting]\label{lem:count}
Consider any bottle whose viruses are some of the viruses of the initial bottle, with halves anywhere, and any round that removes the cells of some of the maximal horizontal or vertical runs of at least four cells of one colour. Let $c\in\{\lR,\lY\}$. Then $H_c\ge V_c$. If $H_c=V_c$, then every cell of colour $c$ that the round removes lies in a vertical run, in a shaft column, that consists of both viruses of one pair and exactly two halves of colour $c$ (four consecutive cells).
\end{lemma}

\begin{proof}
The removed $c$-cells are the cells of the removed runs of colour $c$. Let $\cA$ be the set of removed vertical $c$-runs that contain a virus, and $\cB$ the set of removed horizontal ones. The runs of $\cA$ lie in shaft columns by \G1, and they are pairwise disjoint; so are the runs of $\cB$.

\emph{A run $a\in\cA$} with $k$ viruses, coming from $j$ different pairs. If $j\ge2$, then between two pairs that are consecutive among these $j$ there are at least five cells by \G2, all in the run, and none of them is a virus (a virus there would belong to a pair in between, and that pair would contribute to $a$). So $a$ has at least $5(j-1)$ halves, and $k\le 2j<5(j-1)$. If $j=1$, then $k\le2$ and the run has at least four cells, so at least $4-k\ge k$ halves, with equality only if $k=2$ and the run has exactly four cells. In all cases $a$ has at least $k$ halves, with equality only for ``one whole pair and two halves''.

\emph{A run $b\in\cB$} with $j\ge1$ viruses. Its viruses lie in different shaft columns, and its cells outside the shaft columns hold halves \G1. If $b$ meets $s\ge2$ shaft columns, then $s\ge j$ and $b$ contains the at least three columns between each two consecutive ones, so it has at least $3(s-1)\ge s+1\ge j+1$ halves outside the shaft columns. If $b$ meets one shaft column, then $j=1$, and at least three of its at least four cells lie outside, and $3\ge j+1$.

The halves counted for the runs of $\cA$ lie in shaft columns and those counted for $\cB$ lie outside, so they are all distinct, and every removed $c$-virus lies in a run of $\cA$ or of $\cB$. Hence
\[
H_c\;\ge\;\sum_{a\in\cA}k(a)+\sum_{b\in\cB}\bigl(j(b)+1\bigr)\;\ge\;V_c+|\cB| .
\]
Equality forces $\cB=\emptyset$, every $a\in\cA$ to be a whole pair with two halves, and no removed $c$-half outside the runs of $\cA$. In particular no removed $c$-run is free of viruses: a virus-free vertical run is disjoint from the runs of $\cA$ and has at least four halves, and a virus-free horizontal run has at least three cells outside the shaft columns (four consecutive columns contain at most one shaft column), even if it crosses runs of $\cA$; either way it removes a $c$-half outside the runs of $\cA$.
\end{proof}

\begin{lemma}\label{lem:noslack}
Let $c\in\{\lR,\lY\}$. In the clearing play, all $|w|_c$ capsules $(c,c)$ lock with both halves inside the bottle, every round has $H_c=V_c$, and every half of colour $c$ is eventually removed, as part of a vertical run ``pair plus two halves'' in a shaft column.
\end{lemma}

\begin{proof}
The initial bottle holds $2|w|_c$ viruses of colour $c$: two per pair, and there are as many pairs of colour $c$ as letters $c$ in $u_1,\dots,u_n$ together, that is, in $w$. All of them are removed. Summing Lemma~\ref{lem:count} over all rounds of the play, and using \F5,
\[
2|w|_c=\sum V_c\le\sum H_c\le\#\{\text{halves of colour }c\text{ that enter the bottle}\}\le2|w|_c .
\]
So all inequalities are equalities, and the equality case of Lemma~\ref{lem:count} applies to every round.
\end{proof}

\begin{corollary}\label{cor:vertical}
Every red or yellow capsule locks vertically, inside a shaft column.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:noslack} each of its halves is removed in a shaft column, and by \F1 it was locked in that column. The two halves of a capsule lock in orthogonally adjacent cells, and two shaft columns are never adjacent \G1.
\end{proof}

\begin{lemma}[stack discipline]\label{lem:stack}
For $k=0,\dots,|w|$: after the resolution of capsule $k$, the bottle holds no red or yellow half; in each shaft, the remaining red and yellow viruses are the pairs below some level; and each of the capsules $1,\dots,k$ locked on the then top pair of a shaft, of the capsule's colour.
\end{lemma}

\begin{proof}
Induction on $k$; for $k=0$ this is the initial bottle. Let capsule $k+1\le|w|$ have colour $c$; by \F7 it falls in the bottle left by the resolution of capsule $k$, which holds no blue half. By Corollary~\ref{cor:vertical} it locks at cells $(x_i,y)$ and $(x_i,y+1)$ for some shaft $i$.

\emph{Shaft $i$ has no red or yellow virus left.} Then column $x_i$ never again holds a red or yellow virus, so these halves can never be part of a run with a pair, contradicting Lemma~\ref{lem:noslack}.

\emph{Shaft $i$ has a top pair $P$}, at rows $Y-1,Y$, of colour $d$. By Lemma~\ref{lem:sealed}, $y>Y$. By the induction hypothesis column $x_i$ is empty above row $Y$, so by \F3 we have $y=Y+1$: the capsule stands on $P$.

If $c=d$, the vertical run in column $x_i$ consists of $P$ and the capsule (the cell below $P$ is empty or the floor, and the cell above the capsule is empty), and it is removed. By Lemma~\ref{lem:noslack} the round is tight in both colours, and the capsule's halves are the only red or yellow halves in the bottle, so by Lemma~\ref{lem:count} nothing else red or yellow is removed; blue cells form no run (Lemma~\ref{lem:walls}). No half is left, nothing falls, and the statement holds for $k+1$.

If $c\ne d$, we derive a contradiction. Let $a$ be the half at $(x_i,Y+1)$ and $v$ the upper virus of $P$, at $(x_i,Y)$. While $v$ is present, $a$ rests on it and does not move \F1. By Lemma~\ref{lem:noslack}, $a$ is removed in some round $E$, as part of a vertical $c$-run of four consecutive cells of column $x_i$ that contains both viruses of a pair of colour $c$; and $P$ is removed in some round $E'$, as part of a vertical $d$-run of four consecutive cells: $P$ and two halves of colour $d$.
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{While $v$ is present, column $x_i$ holds no red or yellow half below row $Y$.} Such a half was locked in column $x_i$ \F1 by a red or yellow capsule, hence in phase~1. None was there before capsule $k+1$ (induction hypothesis). A later one was locked while $v$ was the highest red or yellow virus of the column, hence not below row $Y$ (Lemma~\ref{lem:sealed}), and it cannot fall past $v$.
\item \emph{$E'$ does not happen while $a$ is present.} The four cells of the run of $E'$ include rows $Y-1$ and $Y$, so they are rows $Y-3,\dots,Y$, or $Y-2,\dots,Y+1$, or $Y-1,\dots,Y+2$. The last two contain $(x_i,Y+1)$, which holds $a$, of colour $c\ne d$. The first needs $d$-halves below $P$, which (i) excludes.
\item \emph{$E$ does not happen while $v$ is present.} Then $a$ is at row $Y+1$; the run of $E$ has colour $c$, so it does not contain $(x_i,Y)$, and it is rows $Y+1,\dots,Y+4$. These rows hold no virus, since $P$ was the top pair.
\end{enumerate}
By (ii), $v$ is present until $a$ is removed; by (iii), $a$ is not removed while $v$ is present; and a single round cannot remove both, since at its start both are present. So neither round happens, contradicting Lemma~\ref{lem:noslack}.
\end{proof}

\section{Proofs of Theorems \ref{thm:main} and \ref{thm:shuffle}, and membership in NP}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:shuffle}]
The instance has polynomial size by Lemma~\ref{lem:wf}, and it is clearly computable in polynomial time. If $w$ is a shuffle, Lemma~\ref{lem:if} clears the bottle. Conversely, take a clearing play. By Lemma~\ref{lem:noslack} it plays all $|w|$ red and yellow capsules, and by Lemma~\ref{lem:stack} with $k=|w|$, each capsule $t\le|w|$ locked on the top pair of some shaft $\sigma(t)$, and that pair has the colour $w_t$. Shaft $i$ loses its pairs from the top down, so the letters given to $i$ spell a prefix of $u_i$. All $|w|=\sum_i\ell_i$ capsules removed one pair each, so every $u_i$ is read completely, and $w\in u_1\shuffle\cdots\shuffle u_n$.
\end{proof}

\begin{proposition}\label{prop:np}
Under the rules of Section~\ref{sec:offline}, and under each combination of \Rd{ROT-NES} or \Rd{ROT-NOKICK}; \Rd{TOP-WALL}, \Rd{TOP-NES} or \Rd{TOP-LOSS}; \Rd{MATCH-4} or \Rd{MATCH-EXACT}; and \Rd{AG-$\infty$} or \Rd{AG-$k$} for any $k\ge1$ (even with $k$ in the input), the problems \Prob{DM-Clear}, \Prob{DM-Clear-Last}, \Prob{DM-Clear-All}, \Prob{DM-Empty} and \Prob{DM-$k$} are in $\NP$.
\end{proposition}

\begin{proof}
We follow the argument for offline Tetris \cite[Lemma~1]{bdh04}. A certificate is the number $t$ of capsules played and, for each of them, its lock position $(x,y,o)$. The verifier replays the game. For each capsule it checks that the spawn cells are empty, computes the set of lock positions reachable from the spawn position, and checks that the given one is among them. Under \Rd{AG-$\infty$} this is a breadth-first search over at most $4WH$ positions (under \Rd{TOP-NES} and \Rd{TOP-LOSS}, the upper half of a vertical capsule may be in row $H+1$). Under \Rd{AG-$k$}: shifts and turns keep the pivot row, so between two drops the capsule moves within one row, which has at most $4W$ positions $(x,o)$. The search proceeds row by row from the top; in each row it computes, by breadth-first search with distances in the graph of legal shifts and turns of that row, the positions within at most $k$ moves of the spawn position or of a position entered by a drop, and then the positions of the next row entered by a legal drop; a position from which the drop is not allowed is a lock position. A shortest path within a row has fewer than $4W$ moves, so this is polynomial even if $k$ is large. Under \Rd{TOP-LOSS} a lock with a half above row $H$ is rejected. The verifier then writes the halves and runs the resolution: each fall lowers the sum of the heights of the halves, so a settle takes at most $WH^2$ falls, and each round removes at least four cells, so there are at most $WH/4+1$ rounds. Finally it checks the condition of the problem (virus count, emptiness, stop rule) at the appropriate moments. All this takes time polynomial in $WH+p$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We reduce from \Prob{3-Partition} with the numbers in unary. An input that violates the constraints ($\sum_ia_i\ne mK$, or some $a_i\notin(K/4,K/2)$) is a no-instance and is mapped to the fixed no-instance $I(\lR\lY,\lY\lR;\lR\lR\lY\lY)$ (by Theorem~\ref{thm:shuffle}, as $\lR\lR\lY\lY$ is not a shuffle of $\lR\lY$ and $\lY\lR$); an input with $m=0$ is mapped to the yes-instance $I(\lR\lY,\lY\lR;\lR\lY\lY\lR)$. Otherwise, map the input to $I(u_1,\dots,u_{3m};w)$ with $u_i=\lR^{a_i}\lY^{a_i}$ and $w=(\lR^K\lY^K)^m$. Both sides have $mK$ letters of each kind, and $n=3m\ge3$. By Lemma~\ref{lem:S} and Theorem~\ref{thm:shuffle}, the bottle can be cleared if and only if the input has a solution. Here $L=2\max_ia_i<K$ and $|w|=2mK$, so by Lemma~\ref{lem:wf} the instance has size polynomial in $mK$, which is at most the size of the unary input. Since \Prob{3-Partition} is $\NP$-hard in unary, \Prob{DM-Clear} is $\NP$-hard. Every capsule has two halves of one colour, and the bottle obeys the colour rule by Lemma~\ref{lem:wf}.

On yes-instances, the play of Lemma~\ref{lem:if} uses all $p$ capsules without a loss, removes the last virus in the resolution of capsule $p$ and not before, and leaves the bottle empty, so it witnesses \Prob{DM-Clear-Last}, \Prob{DM-Clear-All}, \Prob{DM-Empty} and \Prob{DM-$k$} for $k$ the number of viruses. On no-instances \Prob{DM-Clear} fails, and by the relations of Section~\ref{sec:problems} so do the other four. Membership in $\NP$ is Proposition~\ref{prop:np}.
\end{proof}

\section{Robustness}\label{sec:robust}

\begin{proof}[Proof of Theorem~\ref{thm:robust}]
Membership in $\NP$ is Proposition~\ref{prop:np}. For hardness we check that both directions of Theorem~\ref{thm:shuffle} survive each change of reading; the rest of the proof of Theorem~\ref{thm:main} is unchanged.

\emph{The play of Lemma~\ref{lem:if}} has at most one shift or turn between consecutive drops, so it is allowed under \Rd{AG-$k$} for every $k\ge1$ and under every agility rule as in (a). It never uses the wall kick: its only turns go from horizontal to vertical with the cell above the pivot empty, which succeed in place under both rotation readings. It turns in row $H-1$, never occupies row $H+1$, and keeps rows $H-1$ and $H$ empty at every spawn, so it is legal and has the same outcome under all three top-row readings. All its matches are vertical runs of exactly four cells, which clear under both match rules.

\emph{The converse (Section~\ref{sec:onlyif})} uses only \F1--\F7, and a reading that allows fewer plays (\Rd{AG-$k$}, the rules in (a), \Rd{ROT-NOKICK}) keeps every no-instance a no-instance. Under \Rd{TOP-NES} and \Rd{TOP-LOSS}, the cells of row $H+1$ join the empty cells in \F2; they touch only row $H$, so the set $Z$ in the proof of Lemma~\ref{lem:sealed} is still closed and still misses them. A half that vanishes above the bottle under \Rd{TOP-NES} only lowers the number of halves that enter the bottle in Lemma~\ref{lem:noslack}, so that lemma holds, and it shows that no red or yellow half vanishes in a clearing play; \Rd{TOP-LOSS} allows a subset of the plays of \Rd{TOP-NES}. Under \Rd{MATCH-EXACT}, \F4 becomes ``a round removes the cells of some of the maximal runs of at least four'', and Lemma~\ref{lem:count} is stated for exactly that; the case $c=d$ of Lemma~\ref{lem:stack} uses a vertical run of exactly four cells, which clears under \Rd{MATCH-EXACT}, and Lemma~\ref{lem:walls} needs only that the blue viruses contain no run of four or more.
\end{proof}

\begin{remark}[other kicks and spawn cells]\label{rem:kicks}
\F2 also holds for the additional kicks that the Tetris Wiki describes for \emph{Tetris \& Dr.~Mario} when a capsule turns vertical (one column right, one row down, or both) \cite[Rotation system]{tw}: each keeps one cell of the capsule and adds an orthogonally adjacent one. So the converse direction holds for any order in which those kicks are tried, and the play of Lemma~\ref{lem:if} never needs them. If the capsule appears at other cells of the top row, the play of Lemma~\ref{lem:if} needs at most $W-1$ shifts, and the construction works with headroom $W+6$ instead of $\lceil W/2\rceil+6$.
\end{remark}

\paragraph{The Game Boy version.} Tirmazi et al.\ name the Game Boy release. Its 1990 booklet states or pictures \F1, \F2 up to the kick, \F4 for runs of exactly four, and \F5 \cite{gb90}, but it does not say where a capsule appears, when it locks, or how the resolution is ordered, and we know of no published disassembly of the Game Boy cartridge. Theorem~\ref{thm:main} transfers to the Game Boy game if \F3, \F6 and \F7 hold there, that is, if a capsule appears at the top, locks only on landing, and waits for the resolution of the previous capsule, together with Remark~\ref{rem:kicks} for its spawn cells and kicks and Proposition~\ref{prop:np}'s argument for membership. Under these conditions the converse direction applies verbatim, and the play of Lemma~\ref{lem:if} does not rely on the kick, the top row, the spawn columns or the timing of the stage end.

\section{Remarks and open questions}\label{sec:open}

\paragraph{Why single-coloured capsules.} A natural first design uses two-coloured capsules and shafts of single viruses: in a shaft of width one, a red virus above a yellow one is cleared by the capsules $(\lR,\lR),(\lR,\lY),(\lY,\lY)$, and the reverse order by $(\lY,\lY),(\lR,\lY),(\lR,\lR)$. But then the capsule-level shuffle is not faithful to the shuffle of these three-capsule ``jobs'': with $\alpha=(\lR\lR,\lR\lY,\lY\lY)$ and $\beta=(\lY\lY,\lR\lY,\lR\lR)$, the sequence $\alpha\alpha\alpha$ is a capsule-level shuffle of the three jobs $\alpha,\alpha,\beta$ (deal capsules $1,2$ and $6$ to the first job, $4,8,9$ to the second, and $3,5,7$ to the third). Single-coloured capsules on single-coloured pairs make the capsule-level problem literally the shuffle problem.

\paragraph{Open questions.}
\begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=1pt]
\item \emph{Fixed width.} Is \Prob{DM-Clear} $\NP$-hard on bottles of width $8$, with the height and the sequence unbounded? Tetris is $\NP$-complete with only $8$ columns \cite[Thm.~4.1]{acd20}. Our reduction needs unboundedly many shafts, and the shuffle problem with a fixed number of words is solvable in polynomial time, so a different idea is needed.
\item \emph{Two colours.} Our walls need a colour that no capsule of phase~1 carries. Is the problem $\NP$-hard with two colours of viruses and capsules?
\item \emph{Bottles of the real generator.} Our bottles obey the generator's local colour rule but are mostly blue, while the generator assigns colours in a near-periodic pattern \cite[Virus Generation]{tw}. Is the problem hard on bottles that the generator, suitably generalized, can produce?
\item \emph{The cartridge's capsule source.} The NES repeats a sequence of $128$ capsules. Is the problem hard when the sequence must have period $128$, or must be produced from a seed by the cartridge's procedure?
\item \emph{Survival.} Is it $\NP$-hard to decide whether all $p$ capsules can be placed without a loss? Our instances have a tall empty headroom, and the difficulty lies elsewhere.
\item \emph{The Game Boy cartridge}, at the level of its code (Section~\ref{sec:robust}), and real-time agility with the cartridge's frame timings.
\end{enumerate}

\paragraph{Acknowledgment and AI assistance.}
Under the author's direction, AI assistants (Anthropic's Claude) developed the arguments, drafted this paper, and searched for precedents.

\appendix

\section{Computer checks}\label{app:checks}

The proofs above do not depend on computation. All runs were single processes of under a minute. They used an implementation of the model of Section~\ref{sec:offline} (with the readings \Rd{TOP-NES} and \Rd{ROT-NOKICK} as options) and of the construction of Section~\ref{sec:construction}.

\emph{Lemma~\ref{lem:S}.} For $400$ instances of \Prob{3-Partition} with $m\le3$ ($274$ of them yes-instances), a direct search for a partition and a search for a shuffle agreed on all of them.

\emph{Lemma~\ref{lem:wf}.} For $a=(1,1,1)$, $K=3$; $a=(2,2,3,2,2,3)$, $K=7$; and the no-instance $a=(4,4,4,4,4,6)$, $K=13$, the bottles ($9\times27$, $21\times61$ and $21\times101$, with $30$, $193$ and $367$ capsules) are well-formed and obey the colour rule.

\emph{Lemma~\ref{lem:if}.} The play of Lemma~\ref{lem:if} cleared $I(\lR\lY,\lY\lR;\lR\lY\lY\lR)$ after capsule $16$ of $16$, the instance of $a=(1,1,1)$, $K=3$ after capsule $30$ of $30$, and the instance of $a=(2,2,3,2,2,3)$, $K=7$ after capsule $193$ of $193$ ($28$ phase-1 rounds, all tight, then $165$ blue rounds), each time with an empty bottle; Lemma~\ref{lem:count} was asserted in every round. The same key sequences, replayed under \Rd{TOP-WALL}, \Rd{TOP-NES} and \Rd{ROT-NOKICK}, gave the same results.

\emph{Exhaustive search, phase 1.} For four instances with two shafts in a $5\times25$ bottle, every reachable lock position of every capsule of phase~1 was explored. A bottle without red or yellow cells was reachable exactly when $w$ is a shuffle: $(\lR\lY,\lY\lR;\lR\lY\lY\lR)$, $1$ of $38273$ final bottles; $(\lR\lY,\lY\lR;\lR\lR\lY\lY)$, $0$ of $26745$; $(\lR\lY,\lR;\lR\lY\lR)$, $1$ of $6625$; $(\lR\lY,\lR;\lY\lR\lR)$, $0$ of $5306$. In all four searches Lemma~\ref{lem:count} held in every round (about $15800$ rounds), every tight round was a vertical run of a pair and two halves, and no lock position lay below the highest virus of a shaft.

\emph{Exhaustive search, whole game.} On a smaller instance outside the family of Theorem~\ref{thm:shuffle} (a single shaft with a red pair above a yellow pair, next to one wall column, in a $2\times23$ bottle), with the capsules $(\lY,\lY),(\lR,\lR)$ in the wrong order followed by an unlimited supply of capsules $(\lB,\lB)$, every reachable bottle was explored ($58911$ of them) and none is clear; the same holds under \Rd{TOP-NES} ($58929$ bottles) and \Rd{ROT-NOKICK} ($58071$). With the capsules in the right order the search finds a clearing play.

\emph{Sealing and random play.} Along the play of Lemma~\ref{lem:if} for $a=(2,2,3,2,2,3)$, $K=7$, before each of the $28$ capsules of phase~1, no reachable lock position ($7221$ resulting bottles in all) has a cell below the highest virus of a shaft. In $1036$ random plays of $(\lR\lY,\lY\lR;\lR\lR\lY\lY)$ with $60$ blue capsules each, in which walls were broken while red and yellow viruses remained, no play cleared the bottle, and Lemma~\ref{lem:count} held in all $283$ red or yellow rounds.

\emph{Lemma~\ref{lem:count} on arbitrary bottles.} Starting from instance bottles with two to four shafts, random viruses (pair and wall viruses alike) were deleted and red and yellow halves scattered anywhere; on $251239$ such bottles, the $195566$ colour-rounds that remove a red or yellow virus all satisfied the lemma, the $9289$ tight ones were all of the form ``pair and two halves in a shaft column'', and the smallest value of $H_c-V_c$ was $0$.

\emph{An independent implementation.} A second program, written independently from the text of the rules and of the construction and sharing no code with the first, reproduced the phase-1 searches above exactly (for $(\lR\lY,\lY\lR;\lR\lR\lY\lY)$: $19$, $190$, $2990$ and $26745$ bottles after the four capsules, $6642$ rounds, $4168$ tight) and agreed with the shuffle problem on two further instances: $(\lR\lY,\lR\lY;\lY\lR\lR\lY)$, not a shuffle, $0$ clear bottles among $37697$, and $(\lR\lY,\lR\lY;\lR\lY\lR\lY)$, a shuffle, $1$ among $43339$. It checked a stricter form of Lemma~\ref{lem:count} in every round. It checked Lemma~\ref{lem:sealed} in the worst case (walls intact, no halves, a single red or yellow virus left in a shaft) for every virus position in six instances up to $21\times101$: a flood fill from the spawn cells never reaches a cell of that shaft below the virus. It checked Lemma~\ref{lem:count} on $300000$ further random bottles with two to five shafts and with blue halves as well, checked Lemma~\ref{lem:S} on $340$ instances with $m\le4$, and replayed the play of Lemma~\ref{lem:if} with one move per drop on two instances: every move was legal, the lowest pivot of a shift was in row $T+6$, and the highest locked cell in row $T+2$.

\end{document}